\documentclass[10pt,letterpaper]{amsart}
\usepackage[letterpaper,textwidth=6.45in,textheight=9.1in,centering]{geometry}
\usepackage{newtxtext,newtxmath}
\usepackage{booktabs,array,graphicx}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\credit}{\section*{Acknowledgments} OpenAI's ChatGPT assisted with preparing and checking the manuscript.}
\author[W. Howe]{Will Howe}
\email{\href{mailto:howew@purdue.edu}{howew@purdue.edu}}
\author[G. Huffman]{Grant Huffman}
\email{\href{mailto:huffma97@purdue.edu}{huffma97@purdue.edu}}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\email{\href{mailto:jenwin@purdue.edu}{jenwin@purdue.edu}}
\author[L. Kruer]{Liam Kruer}
\email{\href{mailto:kruerl@purdue.edu}{kruerl@purdue.edu}}
\date{December 15, 2026}
\hypersetup{pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, and Liam Kruer}}
\title[Positive rational solutions of Diophantus IV.24]{Positive Rational Solutions of Diophantus IV.24}
\subjclass[2020]{Primary 11D25; Secondary 11G05, 14H52}
\keywords{Diophantus, rational points, elliptic curves, rational sections}
\hypersetup{pdftitle={Positive Rational Solutions of Diophantus IV.24}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\normdist}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\arctanh}{arctanh}
\begin{document}
\begin{abstract}
For every positive rational \(a\) we construct positive rational numbers \(u,v,w\) satisfying \(u+v=a\) and \(uv=w^3-w\). Diophantus treats \(a=6\) in \emph{Arithmetica} IV.24. Three explicit rational formulas cover the positive rational inputs, and we prove that three are necessary when selection among the formulas is arbitrary. For each fixed \(a\), the possible values of \(u\) are dense in \((0,a)\).
\end{abstract}
\maketitle

\section{An explicit positive solution}

Diophantus asks for a split of a given number into two parts whose product is a cube minus its side, and works with the number \(6\) \cite[IV.24]{Diophantus}. The general tangent construction gives \(w=2-4/a^2\), as in Bachet's commentary \cite[p.~167]{Bachet}. Coray discusses the restriction imposed by positivity \cite[\S1.4]{Coray}. Here and throughout, all three output numbers are required to be positive.

\begin{theorem}\label{thm:exist}
For every \(a\in\Q_{>0}\) there exist \(u,v,w\in\Q_{>0}\) with \(u+v=a\) and \(uv=w^3-w\).
\end{theorem}

\begin{proof}
Put \(s=a^2/4\). In each of the following ranges define \(D,N,M\) as indicated and set
\begin{equation}\label{eq:construct}
 w=1+\frac{N}{D^2},\qquad u=a\frac{M}{D^3},\qquad v=a-u.
\end{equation}
For \(0<s\le 1/4\), set \(H=1-s-9s^2+s^3\) and take
\begin{align*}
 D&=1+s-5s^2-s^3, & N&=4s^2(1+s)H,\\
 M&=(1+s)(1+2s-s^2)H(1-s-5s^2+s^3).
\end{align*}
For \(1/4<s\le1/2\), set \(G=16s^5+100s^4+83s^3+17s^2-3s-1\) and take
\begin{align*}
 D&=16s^3+15s^2+6s+1, & N&=(1+s-4s^2)G,\\
 M&=(s^2+3s+1)(16s^3+28s^2+11s+1)G.
\end{align*}
For \(s>1/2\), take
\[
 D=4s-1,\qquad N=2(2s-1),\qquad M=8s-3.
\]
The polynomial identity
\begin{equation}\label{eq:polynomial}
 4sM(D^3-M)=N(D^2+N)(2D^2+N)
\end{equation}
holds in each of the three cases by expansion. Equivalently, each side has degree at most \(21\) and substitution of \(s=0,1,\ldots,21\) gives the same values. Dividing \eqref{eq:polynomial} by \(D^6\) proves the required product identity.

In the first range, \(D\ge1-5/16-1/64>0\) and \(H\ge1-1/4-9/16>0\). In the second range \(D>0\) and \(1+s-4s^2\ge s>0\). Also \(G>0\) there since \(17s^2-3s\ge5/16\) and \(83s^3\ge83/64\). In the third range \(D,N>0\) directly. Hence \(w>1\) in every case. The product \(uv=w^3-w\) and the sum \(u+v=a\) are positive, so both parts are positive.
\end{proof}

At \(a=2\), the third formula gives \((u,v,w)=(10/27,44/27,11/9)\).

\section{The elliptic curve and density}

Write \(t=a/2\). The change of variables
\[
  E_t\colon Y^2=X^3-X+t^2,\qquad (u,v,w)=(t+Y,t-Y,-X)
\]
translates the two equalities into the equation of \(E_t\). The three positivity conditions are equivalent to \(X<-1\). In one direction, \(uv>0\) and \(w>0\) imply \(w>1\). In the other, \(X<-1\) implies \(Y^2<t^2\). The curve is nonsingular for rational \(t\), since \(27t^4=4\) has no rational solution. Write \(O\) for the point at infinity and put \(P=(-1,t)\), \(Q=(1,t)\), and \(R=(0,t)\). The horizontal line through these points gives \(P+Q+R=O\). The three constructions above give the \(X\)-coordinates of \(3P-2Q\), \(5P+Q\), and \(2P+3Q\), respectively. In particular, the tangent formula at \(Q\) gives \(X(2Q)=1/t^2-2\).

\begin{theorem}\label{thm:dense}
For every fixed \(a\in\Q_{>0}\), the possible values of \(u\) are dense in \((0,a)\).
\end{theorem}

\begin{proof}
Write \(t=h/b\) in lowest terms with \(h,b>0\). The scaling \((x,y)=(b^2X,b^3Y)\) gives the integral model \(y^2=x^3-b^4x+h^2b^4\). By the Nagell--Lutz theorem, rational torsion points on this model have integral coordinates. The tangent at \(R\) gives \(x(2R)=b^4/(4h^2)\), which is nonintegral unless \(h=1\) and \(b\) is even. In that case the chord law gives \(P-Q=(t^2,t^3)\) on \(E_t\) and
\[
 x\bigl(2(P-Q)\bigr)=\frac{b^8-6b^4+1}{4},
\]
which is nonintegral. Thus at least one of \(R\) and \(P-Q\) is of infinite order.

Doubling a point of infinite order places it in the identity circle of \(E_t(\mathbb R)\). Its multiples are dense there. If the real curve has a second component, its bounded oval contains \(P\), since \(-1\) lies between the first two roots of the cubic. Translation by \(P\) gives density on that oval as well. For any real \(u\in(0,a)\), there is a unique real \(w>1\) with \(w^3-w=u(a-u)\), by strict increase on \([1,\infty)\). Approximate the corresponding real point by rational points in the open region \(X<-1\) and project to \(t+Y\).
\end{proof}

\section{A lower bound on the number of formulas}

\begin{theorem}\label{thm:min}
The minimum size of a list of rational-function triples over \(\Q\) that supplies a valid positive solution at each positive rational input is three. At each input the rule may select any defined triple in the list.
\end{theorem}

A formula valid at infinitely many inputs satisfies the two polynomial equalities identically after denominators are cleared. It therefore defines a section of \(E_t\) over \(\Q(t)\). Any formula valid only finitely often can be ignored near the two ends of an interval by making the neighborhoods smaller. On a nonsingular real parameter interval a section extends continuously in projective coordinates across poles. The closed condition \(X\le -1\) excludes \(O\) locally, since for bounded \(t\) the real affine curve has \(X\) bounded below and approaches \(O\) only as \(X\) tends to positive infinity. Consequently simultaneous strict failure of two sections at a real parameter implies failure at nearby rational parameters.

\subsection*{Sections and their real positions}
The generic points are generated by \(P,Q\). For a direct proof, start with the affine equation and remove \(Y=t\). Substituting \(L=Y-t\) identifies the ring with \(\Q[X,L,L^{-1}]\), since \(2t=(X^3-X)/L-L\). Passing to the generic fibre localizes this factorial ring at the nonzero polynomials in \(t\). Therefore every divisor on the complete smooth curve is equivalent to one supported on \(O,P,Q,R\). Now use the identification of the elliptic curve with its degree-zero Picard group and the relation \(R=-P-Q\). This is the generic group studied in \cite{Eikenberg,Tadic}.

Put \(c=(4/27)^{1/4}\). For \(0<t<c\), write \(f(X)=X^3-X+t^2\) and let its roots be \(\alpha<-1<0<\beta<\gamma<1\). The bounded oval lies over \([\alpha,\beta]\). Define
\[
 \Omega=\int_{\alpha}^{\beta}\frac{dx}{\sqrt{f(x)}},\quad
 p=\frac1\Omega\int_{\alpha}^{-1}\frac{dx}{2\sqrt{f(x)}},\quad
 q=\frac1\Omega\int_1^\infty\frac{dx}{2\sqrt{f(x)}},\quad
 z=\frac1\Omega\int_{t^2}^{\beta}\frac{dx}{2\sqrt{f(x)}}.
\]
Use \(dX/(2Y\Omega)\) to obtain positions modulo one on the identity circle from \(O\) and on the oval from \(T=(\alpha,0)\). Translation preserves this differential, and \(2T=O\), so the positions add with the component recorded separately. The upper oval runs from position zero to \(1/2\), and the upper branch on the identity circle has positions between \(-1/2\) and zero. The points \(P,Q,P-Q=(t^2,t^3)\) have positions \(p,-q,1/2-z\). In particular \(p+q=1/2-z\). Writing \(\normdist{x}\) for the distance to the nearest integer, we have
\begin{equation}\label{eq:oval}
 X(iP+jQ)\le-1
 \quad\Longleftrightarrow\quad i\text{ odd and }\normdist{ip-jq}\le p.
\end{equation}
Strict inequality in the distance corresponds to \(X<-1\).

\subsection*{Monotonicity and endpoint limits}
Changing variables to \(y=\sqrt{f(x)}\) along the two short arcs gives
\begin{equation}\label{eq:arcs}
 \Omega p=\int_0^t \frac{dy}{3x_L^2-1},\qquad
 \Omega z=\int_0^{t^3}\frac{dy}{1-3x_B^2},
\end{equation}
where \(x_L\le-1\) and \(t^2\le x_B\le\beta\) satisfy \(x^3-x=y^2-t^2\). To compare the integrals at different parameters, rescale \(y\) to \(tv\) and \(t^3v\), respectively, for \(0\le v\le1\). In the first, \(|x_L|\) increases with \(t\) for \(v<1\). In the second, \(x_B\) increases because \(t^2-t^6v^2\) does. The ratio of the two prefactors is \(1/t^2\), so \(p/z\) strictly decreases.

Also \(z\) strictly increases. Under \(r=(\beta-x)/(\beta-\alpha)\), the value \(2z\) is the fraction of the mass of the density \([r(1-r)(1+\lambda r)]^{-1/2}\) on \((0,1)\) lying below \(r_0=\beta^3/(\beta-\alpha)\), where \(\lambda=(\beta-\alpha)/(\gamma-\beta)\). Here \(\beta-t^2=\beta^3\). Both \(r_0\) and \(\lambda\) increase with \(\beta\), as follows by differentiating
\[
 2(\beta-\alpha)=3\beta+\sqrt{4-3\beta^2},\qquad
 2(\gamma-\beta)=\sqrt{4-3\beta^2}-3\beta.
\]
The root \(\beta\) increases with \(t\). Increasing \(\lambda\) increases the fraction to the left of any fixed cut, since the ratio of the new density to the old one is decreasing.

For the period, the substitution \(x=\alpha+(\beta-\alpha)\sin^2\theta\) gives
\begin{equation}\label{eq:period}
 \Omega=2\int_0^{\pi/2}\frac{d\theta}
 {\sqrt{(\gamma-\alpha)\cos^2\theta+(\gamma-\beta)\sin^2\theta}}.
\end{equation}
It has a positive finite limit as \(t\downarrow0\), so \(p\to0\), \(z/p\to0\), and \(q\to1/2\) by \eqref{eq:arcs}. As \(t\uparrow c\), the two right roots coalesce at \(d=1/\sqrt3\) and \(\alpha\to-2d\). Formula \eqref{eq:period} shows that \(\Omega\) diverges. The unnormalized integrals for \(p,q\) converge to positive finite values. To justify convergence at the moving left endpoint, substitute \(x=\alpha+v^2\) before taking the limit. In the limiting polynomial \(f(x)=(x+2d)(x-d)^2\) use \(v=\sqrt{(x+2d)/(3d)}\). This gives
\begin{equation}\label{eq:limit}
 p,q\to0,\qquad \frac{q}{p}\longrightarrow L=\frac{\arctanh(3e)}{\arctanh(e)},\qquad
 e=\sqrt{(2-\sqrt3)/3},\qquad 4.71<L<4.72.
\end{equation}
The bounds follow by enclosing \(e\) between \(0.29885\) and \(0.29886\) and summing the first sixty terms of the series for \(\arctanh x\), whose omitted tail is at most \(x^{121}/(121(1-x^2))\) for \(0<x<1\).

\subsection*{The two candidate sections}
Suppose two formulas suffice. A section valid along a sequence tending to zero has \(i\) odd and \(j\) even by \eqref{eq:oval}. Its position modulo one is \((i+j)p+jz\). Since \(z/p\to0\), we must have \(|i+j|\le1\). After reversing sign as needed, \(i+j=1\) and strict success forces \(j<0\). Thus the first section is
\[
 U=(2k+1)P-2kQ,\qquad k\ge1,
\]
with position \(p-2kz\). It fails strictly wherever \(p<kz<1/2\). Near \(c\) its position is \((2k+1)p+2kq\), strictly between \(p\) and \(1/2\), so the second formula must work along a sequence tending to \(c\). In particular both formulas are valid infinitely often. Write the other section as \(V=rP+jQ\). By \eqref{eq:oval} and \eqref{eq:limit}, after sign reversal if necessary,
\begin{equation}\label{eq:V}
 r\text{ odd},\qquad j\ge1,\qquad |r-Lj|\le1,\qquad r+j\ge5j.
\end{equation}
Indeed \(j=0\) would force \(V=\pm P\), which never works strictly. For \(j=1\) we get \(r=5\), and for \(j\ge2\) use \(L>4.71\).

On any interval where \(U\) fails strictly, the real quantity
\[
 rp-jq=(r+j)p+jz-j/2
\]
must stay within \(p<1/2\) of a single integer. This follows from continuity, the closed condition, and density of the rational parameters. We use the following rational enclosures, recorded as floors.
\[
\begin{array}{c|rrrrrrrrr}
100t&23&28&34&40&44&48&54&55&58\\
\lfloor4096p\rfloor&167&197&228&254&267&276&281&281&273\\
\lfloor4096z\rfloor&18&33&61&101&138&186&293&318&418
\end{array}
\]
For verification, put \(S=P\) or \(P-Q\) and start with \(n=0\). Perform eleven iterations
\[
 m=\frac{3X^2-1}{2Y},\quad
 X'=m^2-2X,\quad Y'=m(X-X')-Y,\quad n'=2n+\mathbf 1_{Y'>0}.
\]
All operations can be enclosed by rounding the lower and upper endpoints outward to multiples of \(2^{-160}\) at each step. Every divisor and tested sign excludes zero. The initial position on the upper oval has first binary digit zero, and each successive double lies on the identity circle, where positive \(Y\) means fractional position above \(1/2\). Thus the iterations yield \(\lfloor4096p\rfloor\) and \(\lfloor4096(1/2-z)\rfloor\), respectively. Subtract the second from \(2047\) to obtain the last row.

\subsection*{Excluding all pairs}
If \(k=1\), the table at \(t=0.54\) gives \(p<z\) and \(q/p>5.2\). The ratio monotonicity gives strict failure of \(U\) from this point to \(c\). The single integer for \(V\) is zero by the limit at \(c\). Hence \(r>5.2j-1\), so \eqref{eq:V} gives \(j\le4\). For \(j=1,2,3,4\), the possible odd values of \(r\) from \eqref{eq:V} are \(5,9,15,19\), of which only \(5\) and \(15\) satisfy the new bound. Therefore \(V=W\) or \(3W\), for \(W=5P+Q\). At \(t=1\) the chord law gives \(X(U)=3\), \(X(W)=-255/361\), and \(X(3W)>0\), using \(Y(W)=7981/6859\) for the last computation. Both sections thus fail at this rational input.

For \(2\le k\le15\), take the following intervals:
\[
\begin{array}{c|rrrr}
k&2\text{--}4&5\text{--}6&7\text{--}10&11\text{--}15\\
100A&44&34&28&23\\
100B&58&55&48&40
\end{array}
\]
The enclosures give \(p(A)<kz(A)\) and \(kz(B)<1/2\), so \(U\) fails throughout by the two monotonicities. At \(A\) we have \(q>6p\), excluding \(j=1\) because \(-1/2<5p-q<-p\). For \(j\ge2\), write \(\Delta p=p(B)-p(A)\) and similarly for \(z\). The table gives \(\Delta p>0\) and
\[
 (r+j)\Delta p+j\Delta z\ge2(5\Delta p+\Delta z)>p(A)+p(B).
\]
For example, the first column gives lower bound \(2(5\cdot5+279)/4096\) on the left and upper bound \(542/4096\) on the right. The change is too large for the two endpoint positions to be within their respective distances of one integer.

For \(k\ge16\), take \(A=1/\sqrt{2k}\) and \(B=2A\). Throughout \((0,B]\) substitution in \(f\) gives \(-1.1<\alpha<-1\), \(0<\beta<0.13\), and \(0.92<\gamma<1\). It follows from \eqref{eq:period} that \(\Omega>2\) and \(\Omega(A)/\Omega(B)\ge\sqrt{0.79}\), by comparing the two coefficients under the square root, whose ratios at \(B\) versus \(A\) are at least \(1.92/2.1\) and \(0.79\). Formula \eqref{eq:arcs} gives
\[
 \frac{p(A)}{z(A)}<\frac1{2A^2}=k,\qquad
 kz(B)\le\frac{kB^3}{2(1-3\cdot0.13^2)}
      =\frac{B}{1-3\cdot0.13^2}<\frac12 .
\]
Thus \(U\) again fails on the whole interval. On the left arc \(x_L^2=1+(t^2-y^2)/|x_L|\le1+t^2\), so
\[
 \frac{p(B)}{p(A)}\ge\frac{4\sqrt{0.79}}{2+3/8}>\frac75.
\]
Since \(r+j\ge6\) and \(z\) increases, the change in \(rp-jq\) exceeds \(6(p(B)-p(A))>p(A)+p(B)\), the same contradiction. This finishes the lower bound in Theorem~\ref{thm:min}. \qed

\credit

\end{document}